\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm,top=25.5mm,bottom=26mm,headheight=15pt,headsep=12pt,footskip=28pt]{geometry}
\usepackage{microtype,booktabs,fancyhdr,tikz}
\usepackage[font=small,labelfont=bf,labelsep=period,hypcap=false]{caption}
\usepackage{hyperref}
\input{glyphtounicode}
\definecolor{sea}{HTML}{09655F}
\definecolor{ink}{HTML}{182D40}
\definecolor{muted}{HTML}{506477}
\definecolor{ochre}{HTML}{B54A21}
\definecolor{pale}{HTML}{E5F1F0}
\definecolor{sand}{HTML}{FFE6CF}
\colorlet{rust}{ochre}
\colorlet{soft}{muted}
\definecolor{slate}{HTML}{91A9B2}
\hypersetup{pdftitle={Two Centers of a Hyperbolic Wall},
 pdfauthor={Mingli Yuan},pdfsubject={Divisor pairs, integral half-turns and conformal slit maps},
 pdfkeywords={hyperbolic geometry, Lorentz lattice, conformal radius, Blaschke product, Pell equation, Cayley tree, MSC2020 51M10, 30C20, 11D09},
 colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea}
\fancypagestyle{opening}{\fancyhead{}}
\newtheoremstyle{article}{7pt}{6pt}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem*{mainthm}{Recognition theorem}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathbb D}
\newcommand{\HH}{\mathbb H}
\newcommand{\LL}{\mathcal L}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\N}{N_0}
\newcommand{\rot}{K}
\newcommand{\g}{\Gamma}
\newcommand{\bign}{n_m}

\newcommand{\diam}{\mathcal A}
\newcommand{\sq}{\sqrt{2}}
\newcommand{\runin}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}
\DeclareMathOperator{\arcosh}{arcosh}
\DeclareMathOperator{\den}{den}
\DeclareMathOperator{\crad}{crad}

\DeclareMathOperator{\Comp}{Comp}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Rea}{Re}
\newcommand{\figmark}[3]{\fill[#1] (#2,#3) circle[radius=1.85pt];}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\fontsize{23}{27}\selectfont\bfseries\color{ink}Two Centers of a Hyperbolic Wall\par}
\vspace{4pt}
{\large\color{sea}Divisor pairs, integral half-turns and conformal slit maps\par}
\vspace{7pt}
{\large Mingli Yuan\par}
\end{center}
\vspace{-5pt}
\begin{abstract}
\noindent
An odd integral wall in the hyperbolic plane has a center selected by
the lattice. An observer singles out a second point by perpendicular
projection. Squaring about the first center produces a pointed
geodesic slit disk. We characterize these disks by the tip modulus
and the conformal radius. The two numbers recover the unordered
divisor pair and the exact denominator of the half-turn about the foot.
With the observer at the root they also recover the entire reduced
word leading to the wall, up to a symmetry of the square.
At each depth the smallest tip modulus and conformal radius occur
along a commutator ray and the largest along a straight branch.
\end{abstract}
% MSC2020
\vspace{-5pt}
{\small\noindent\hspace*{2.5em}%
\par}
\vspace{-4pt}

\section{From a boundary address to a wall}
A point left uncovered by the open squares of the dyadic Cayley
domain can have several addresses \cite[Prop.~2.2 and Thm.~3.2]{ideal}. Choose
one address and follow its letters in the regular ideal tiling of
\cite[\S2]{cayley}. Each step crosses a wall. How much of this
history can one recover from a slit made at the last wall?

In Figure~\ref{fig:white} the letter $A$ selects the upper right square.
The return tile $AA^{-1}$ lies in the central block. The three remaining
tiles give the permitted continuations.
\vspace{-3pt}
\begin{center}
% Figure 1. Exact dyadic recursion through depth four.
% The marked segment joins (1+i)/2 to 1+i in the original coordinates.
% The square coordinates are (x-y,x+y). Directions 1,2,3,4 denote
% A, B, A inverse, B inverse. All steps except immediate reversal survive.
\newcommand{\tiles}[2]{%
  \fill[sea] (-1,-1) rectangle (1,1);
  \ifnum#1>0\relax
    \edef\nextlevel{\number\numexpr#1-1\relax}%
    \foreach \dx/\dy/\letter/\opposite in
        {1/1/1/3,-1/1/2/4,-1/-1/3/1,1/-1/4/2}{%
      \ifnum#2=\opposite\relax\else
        \begin{scope}[shift={(\dx,\dy)},scale=.5]
          \edef\childcall{\noexpand\tiles{\nextlevel}{\letter}}\childcall
        \end{scope}
      \fi}%
  \fi}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[x=1.085cm,y=1.085cm]
 \fill[sand] (0,0) rectangle (2,2);
 \draw[soft!65,thin] (-2,0)--(2,0) (0,-2)--(0,2);
 \fill[sea] (-1,-1) rectangle (1,1);
 \draw[ink,semithick] (-2,-2) rectangle (2,2);
 \draw[rust,thick] (0,0) rectangle (2,2);
 \draw[rust,thin] (1,0)--(1,2) (0,1)--(2,1);
 \node[text=ink,font=\small] at (1.5,1.5) {$AA$};
 \node[text=ink,font=\small] at (.5,1.5) {$AB$};
 \node[text=ink,font=\small] at (1.5,.5) {$AB^{-1}$};
 \node[white,font=\small] at (.5,.5) {$AA^{-1}$};
 \node[white,font=\small] at (-.53,-.5) {$R_{\varnothing}$};
 \node[soft] at (-1.45,1.46) {$B$};
 \node[soft] at (-1.45,-1.46) {$A^{-1}$};
 \node[soft] at (1.45,-1.46) {$B^{-1}$};
 \node[below=5pt,font=\small\bfseries,text=ink] at (0,-2) {After the first letter $A$};
\end{scope}
\begin{scope}[shift={(5.28,0)},x=1.085cm,y=1.085cm]
 \tiles{4}{0}
 \draw[ink,semithick] (-2,-2) rectangle (2,2);
 \draw[rust,thick] (0,0) rectangle (2,2);
 \draw[rust,line width=1.65pt] (0,1)--(0,2);
 \fill[rust] (0,1) circle[radius=1.9pt];
 \fill[rust] (0,2) circle[radius=2.1pt];
 \node[above=0.5pt,font=\footnotesize,text=rust] at (0,2) {$1+i$};
 \node[below=5pt,font=\small\bfseries,text=ink] at (0,-2) {Squares through depth four};
\end{scope}
% The Poincare chart is rotated by +pi/2, with A pointing northeast.
\begin{scope}[shift={(10.56,0)},x=2.17cm,y=2.17cm]
 \fill[pale] (0,0) circle[radius=1];
 \fill[sand] (0,1) arc (90:0:1) arc (-90:-180:1) -- cycle;
 \draw[ink,semithick] (0,0) circle[radius=1];
 \draw[soft!75,thin] (-.5,-.5)--(0,0)--(.5,-.5) (0,0)--(-.5,.5);
 \draw[sea,very thick] (0,0)--(.5,.5);
 \draw[rust,thick] (0,1) arc (-180:-90:1);
 \pgfmathsetmacro{\fc}{1/(6+sqrt(10))}
 \pgfmathsetmacro{\cc}{1-1/sqrt(2)}
 \pgfmathsetmacro{\aend}{atan((5*\fc-1.25)/(\fc+.25))}
 \draw[sea,thick] (-.5,.5) arc[start angle={atan(3)-180},end angle=\aend,radius={sqrt(5/8)}];
 \fill[ink] (0,0) circle[radius=1.7pt] node[below=2pt] {$O$};
 \fill[ink] (.5,.5) circle[radius=1.7pt] node[above=1pt] {$AO$};
 \fill[ink] (-.5,.5) circle[radius=1.7pt] node[above=1pt] {$P$};
 \fill[rust] (\fc,5*\fc) circle[radius=1.8pt] node[above right=0.7pt,text=rust] {$F$};
 \fill[rust] (\cc,\cc) circle[radius=1.8pt] node[below=4pt,text=rust] {$C$};
 \node[below=5pt,font=\small\bfseries,text=ink] at (0,-1) {The wall across $[O,AO]$};
\end{scope}
\end{tikzpicture}

\captionof{figure}{The orange outline follows $A$. The heavy segment
belongs to both the $A$ and $B$ branches. On the right the wall bisects
$[O,AO]$ at $C$. The perpendicular from $P=BO$ meets it at $F$.}
\label{fig:white}
\end{center}

A reduced word forbids adjacent inverses. For a string $w=s_1\cdots s_k$ put
\[
 z(w)=\sum_{j=1}^k 2^{1-j}\delta(s_j),\qquad
 (\delta(A),\delta(B),\delta(A^{-1}),\delta(B^{-1}))=(1,i,-1,-i).
\]
Take $z(\varnothing)=0$. The first two panels use $Tz=(1+i)z$
as in \cite[\S2]{ideal}, labeling $1+i$ in the original coordinates.
The right panel shows the regular tiling in a Poincar\'e chart.

\newpage
Let $S_w,R_w$ be the closed $\ell^1$ balls about $z(w)$ of radii
$2^{1-|w|},2^{-|w|}$. Let $\Omega$ be the union of the interiors of
$R_w$ over reduced words, including the empty word. The T-square
construction \cite{cornell} and the rule forbidding a reversal
\cite{think} both occur in this picture.

\begin{prop}[Addresses and approaches]\label{prop:white}
Put $\mathcal E_n=S_\varnothing\setminus\bigcup_{|w|\le n}\operatorname{int}R_w$
over reduced words. For $n\ge0$,
\[
 \mathcal E_n=\bigcup_{|v|=n+2} S_v,\qquad
 \frac{\operatorname{area}(\mathcal E_n)}{\operatorname{area}(S_\varnothing)}
      =\left(\frac34\right)^{n+1}.
\]
The intersection $\mathcal E_\infty=\bigcap_n\mathcal E_n$ equals
$\partial\Omega$ and consists of the landings
of infinite reduced words. For $p\in\mathcal E_\infty$, the number
of infinite labeled paths landing there is
\[
 \#\pi_0(\mathcal E_\infty\setminus\{p\})
     -\mathbf 1_{\{p\in\bigcup_w R_w\}} .
\]
Here $\pi_0$ denotes the set of connected components.
\end{prop}
\begin{proof}
The finite formula and the landing description are
\cite[Prop.~2.2]{ideal}. By \cite[Thms.~3.2 and~6.1]{ideal}, the
component count equals the number of prime ends above $p$.
Exactly one of them lies outside the word ends when $p$ lies on
a finite block, and none otherwise. Subtracting gives the formula.
\end{proof}
\runin{Ambiguity of the first letter}
In $T$ coordinates each letter gives a pair of signs with successive
weights $1,1/2,\ldots$. A reversal occurs exactly when both signs
change in one step. Two first letters require a quadrant boundary,
hence $(0,y)$ with $1\le y\le2$ or one of its three quarter-turns.
Every such point admits both choices. For zero, start with either sign
and use the opposite sign forever after. For $y$, start with two plus
signs and realize any tail in $[-1/2,1/2]$. Indeed each coordinate $x$
encodes binary digits of $(x+2)/4$ by reading $+$ as $1$ and $-$ as $0$.
Thus there are at most two expansions per coordinate. At $(0,3/2)$
both tails for $y$ give zero, so all four address combinations work.

At $p=(1+i)/2$ the words $AB(A^{-1})^\infty$ and $BA(B^{-1})^\infty$
land together. The root block supplies a third approach but no third
word. The three prime ends have distinct Klein directions
\cite[Cor.~6.3 and Fig.~4]{cayley}. Thus the paths in
Proposition~\ref{prop:white} retain their labels even at a shared point.
\begin{center}
% Figure 2. Orthogonal projection on a diameter of the Poincare disk.
\newcommand{\wallpanel}[4]{%
  \begin{scope}[shift={(#1,0)},x=2.93cm,y=2.93cm]
  \fill[pale] (-1,0) arc (180:0:1) --cycle;
  \draw[color=slate,semithick] (-1,0) arc (180:0:1);
  \draw[ink,thick] (-1,0)--(1,0);
  \draw[slate,thin,densely dashed] (0,0)--(0,1);
  \pgfmathsetmacro{\rx}{(#3-1)/(#3+1+sqrt(2))}
  \pgfmathsetmacro{\ry}{sqrt(2)*#2/(#3+1+sqrt(2))}
  \pgfmathsetmacro{\ft}{(sqrt(#3)-1)/(sqrt(#3)+1)}
  \pgfmathsetmacro{\cc}{(1+\ft*\ft)/(2*\ft)}
  \pgfmathsetmacro{\rr}{\cc-\ft}
  \pgfmathsetmacro{\ang}{asin(\ry/\rr)}
  \foreach \sg in {-1,1}{
    \begin{scope}[xscale=\sg]
      \draw[sea,thick] (\ft,0) arc[start angle=180,end angle=180-\ang,radius=\rr];
      \draw[sea,thin] (\ft-.038,0)--(\ft-.038,.038)--(\ft,.038);
      \figmark{sea}{\rx}{\ry}
      \figmark{ochre}{\ft}{0}
    \end{scope}
  }
  \node[below,font=\small] at (-\ft,-.01) {$F_-$};
  \node[below,font=\small] at (\ft,-.01) {$F_+$};
  \figmark{ink}{0}{0}
  \node[below,font=\small] at (0,-.01) {$C$};
  \node[above,font=\small] at (0,1.005) {$m=#2$};
  #4
  \end{scope}}
\begin{tikzpicture}
\wallpanel{0}{3}{5}{}
\wallpanel{7.3}{7}{25}{
  \pgfmathsetmacro{\centerheight}{7*sqrt(2)/(10+sqrt(2))}
  \draw[sea,thick] (0,0)--(0,\centerheight);
  \figmark{sea}{0}{\centerheight}
}
\end{tikzpicture}

\captionof{figure}{The wall selected by $A$, now drawn as a diameter.
Green observers at reading $m$ project to the marked feet. At $7$ the
middle foot coincides with $C$.}
\label{fig:feet}
\end{center}

\newpage
\subsection*{One wall and two centers}
The two drawings share labeled paths. Their intrinsic distances
differ from the first step \cite[Lemma~8.1]{cayley}.
In the hyperboloid model the letter $A$ selects the edge from
$O=(1,0,0)$ to $AO=(3,2,-2)$ \cite[Cor.~3.2]{cayley}.
Its perpendicular bisector is the wall $m=H-X+Y=0$.
The edge midpoint $C=(2,1,-1)/\sq$ is the arithmetic center of the wall. The observer $P=BO=(3,2,2)$
in Figure~\ref{fig:white} has reading $3$. Its foot on the wall is
$F=(6,5,-1)/\sqrt{10}$.

The two observers at reading $3$ are exchanged by reflection in
$OC$. Their feet lie at signed distances $\pm\tfrac12\log5$ from
$C$. At $7$ the distances are $0,\pm\log5$
\cite[Thm.~1.1 and \S9]{cayley}. Only the middle observer at $7$
is a neighbor of $O$ (Figure~\ref{fig:feet}).

\runin{The inverse question}
Can we read this displacement from a single conformal image?

Throughout, hyperbolic curvature is $-1$. A \emph{pointed geodesic slit
disk} is the unit disk $\D$ with a hyperbolic ray removed, including its
interior endpoint, and with a marked point in the remaining domain.
Normalize the marked point to $0$ by a disk automorphism. Write $r$ for
the modulus of the tip and $\rho$ for the conformal radius of the
remaining domain at $0$. Here $\crad(V,z)=|f'(0)|$ for a conformal
bijection $f:\D\to V$ with $f(0)=z$. We identify configurations by
ambient disk isometries, allowing reflection unless stated otherwise.

To associate a slit to a wall, choose a point $X$ on it, send $X$ to $0$
and straighten the wall to the imaginary diameter by a disk automorphism.
Squaring identifies the two sides. On the side containing the observer
it gives a conformal bijection to $\D\setminus(-1,0]$. Mark the image of the
observer. We call the slit \emph{arithmetic} if it arises in this way
from an integral observer and the distinguished point $X=C$ of an odd
integral wall, as defined in Section~\ref{sec:model}.

\begin{mainthm}
Given a pointed geodesic slit disk, form
\begin{equation}\label{eq:recognition}
 b=\frac{2\sqrt r}{1+r},\qquad \eta=\frac{\rho^2}{b^2},\qquad
 E=\frac{\rho^2-\eta^2}{\eta(1-\eta)},\qquad
 M=\sqrt{\frac{\eta}{1-\eta}}.
\end{equation}
Then $0<\eta<1$ and $0\le E<1$. The slit is arithmetic if and only if
\begin{itemize}
\setlength{\itemsep}{0pt}
\item $M$ is a positive odd integer,
\item $(1+\sqrt E)/(1-\sqrt E)=p/q$ is rational in lowest terms, $p\ge q>0$,
\item $(M^2+1)/(2pq)$ is the square of a positive integer $d$.
\end{itemize}
The observer has reading $M$ and unordered divisor pair $\{dp,dq\}$.
The half-turn about the foot has denominator $pq$ in the Lorentz
lattice. It is integral precisely when the normalized slit is radial.
\end{mainthm}

In the arithmetic case the observer and wall are determined up to simultaneous integral
isometry, including reflection. In the orientation-preserving group the
two orders of an unequal pair remain distinct. Sections~\ref{sec:model}--\ref{sec:arithmetic}
establish the discrete statements. Sections~\ref{sec:analysis}--\ref{sec:inverse}
prove the analytic ones and the converse.

\runin{What the last wall records}
The tree and the divisor coordinates are given in \cite{cayley}.
Theorem~\ref{thm:prefix} recovers the word from the two slit
measurements. Theorem~\ref{thm:bounds} finds their extrema at fixed depth.
\newpage
\section{Null coordinates on an integral wall}\label{sec:model}
Let $\LL=\Z^3$ with the Lorentz pairing
\[
 \ip{P}{P'}=HH'-XX'-YY',\qquad Q(P)=\ip{P}{P},
 \qquad P=(H,X,Y).
\]
Use the upper sheet $\HH=\{Q=1,\ H>0\}$ with
$\cosh d(P,P')=\ip P{P'}$. Write $O=(1,0,0)$, $\Lambda=\HH\cap\LL$,
and let $\g$ be the determinant-one integral isometry group preserving
this sheet. An \emph{odd wall} has a normal $N\in\LL$ of square $-1$
whose time coordinate is odd. All three coordinates are then odd,
by reduction modulo four. Put
\[
 W_N=\{P\in\HH:\ip PN=0\},\qquad U_N=\{P\in\HH:\ip PN>0\}.
\]
For an observer $P$ off the wall, choose the sign of $N$ by
requiring $P\in U_N$. The time coordinate of $N$ may have either sign.
A vector of $\Lambda$ has odd time coordinate and even spatial
coordinates, so an odd wall contains no integral observer.

\subsection{The reference frame}
For the root wall set
\[
 \N=(1,1,-1),\qquad e_+=(1,1,0),\qquad e_-=(1,0,-1).
\]
These three vectors in order $(e_+,e_-,\N)$ have determinant one.
The first two are primitive future null vectors with $\ip{e_+}{e_-}=1$,
orthogonal to $\N$. The wall has the unit-speed parametrization
\begin{equation}\label{eq:wall}
 W(t)=\frac{e^t e_+ + e^{-t} e_-}{\sq},\qquad
 C=W(0)=\frac{(2,1,-1)}{\sq}.
\end{equation}
Indeed $\ip{W(s)}{W(t)}=\cosh(t-s)$. The only future integral
vector perpendicular to $\N$ with square two is $e_++e_-$, since
$Q(ae_++be_-)=2ab$. This property determines the \emph{arithmetic
center} $C$ by the condition $\sq C\in\LL$.

An observer has coordinates
\begin{equation}\label{eq:uv}
 m=\ip P{\N}=H-X+Y,\quad u=\ip P{e_+}=H-X,\quad
 v=\ip P{e_-}=H+Y.
\end{equation}
Both $u$ and $v$ are positive. The upper-sheet equation gives
\begin{equation}\label{eq:recovery}
 P=v e_+ + u e_- -m\N=(u+v-m,v-m,m-u),\qquad 2uv=1+m^2 .
\end{equation}
For integral $P$ and $m>0$ this is exactly the ordered divisor
parametrization of $\bign=(m^2+1)/2$ from \cite[Eqs.~(4.1) and (4.2)]{cayley}.
Conversely, for positive odd $m$ and $uv=\bign$ with $u,v$ positive
integers, $u+v\ge\sqrt{2(1+m^2)}>m$. Thus \eqref{eq:recovery} gives
an integral observer. The involution
$\sigma(H,X,Y)=(H,-Y,-X)$ fixes the normal, reverses the parameter
$t$ and exchanges $u,v$.

\runin{Why oddness is needed}
For $N=(0,1,0)$ a square-two vector in $N^\perp$ would require
$H^2-Y^2=2$, impossible modulo four. This even wall does contain
a square-one vector, namely $O$. The two parity classes require
different integral normalizations.

\newpage
\subsection{Exchanging the observer and the wall}\label{sec:duality}
The observer can vary while the wall stays fixed, or the observer can
stay at $O$ while the wall varies. The relation between these descriptions
uses the stabilizers of a point and a normal.

\begin{lemma}[Two orbits used here]\label{lem:orbits}
The group $\g$ acts transitively on $\Lambda$, with stabilizer of $O$
the four rotations $\rot$ through multiples of $\pi/2$. It acts simply
transitively on the set of odd unit spacelike normals.
\end{lemma}
\begin{proof}
For the first assertion use \cite[Thm.~3.1 and Cor.~3.2]{cayley}
and the stabilizer computation following that corollary. An element
fixing $O$ restricts to an orientation-preserving signed permutation
of the spatial axes.

For the second assertion use the equivariant bijection of
\cite[Prop.~3.4]{cayley} between directed edges and odd normals,
\[
                 (V\longrightarrow V')\longmapsto (V'-V)/2 .
\]
The group is transitive on sources. The four rotations at a source
act simply transitively on its outgoing edges. This proves both
transitivity and freeness on the normals. In the opposite signature,
with the spatial coordinates first, the corresponding odd orbit and
its endpoint pairing are in \cite[Thms.~5.3 and~5.5]{panti}.
\end{proof}
\begin{cor}\label{cor:orbit}
For $m>0$ odd there is a bijection
\[
 \{P\in\Lambda:\ip P{\N}=m\}
 \ \longrightarrow\
 \rot\backslash\{N\in\LL:Q(N)=-1,\ N_H=m\},\quad
 gO\longmapsto [g^{-1}\N].
\]
\end{cor}
\begin{proof}
Replacing $g$ by $gk$ rotates the normal by $k^{-1}$. Conversely, the
unique $g$ with $gN=\N$ gives the inverse $[N]\mapsto gO$.
\end{proof}
This is the change of observer in \cite[\S4]{cayley}. It gives
each oriented odd wall an ordered null basis and a distinguished
center. The count $\tau(\bign)$ of classes, where $\tau$ counts positive
divisors, also follows from Jacobi's two-square formula \cite{hirschhorn}
applied to $x^2+y^2=m^2+1$. Every odd prime dividing $m^2+1$ is $1\bmod4$
since $m$ has order four modulo it.

\runin{Orienting the edge from the root}
Take $O$ as observer. For a directed edge $V\to V'$ with normal $N$,
\[
   2\ip ON=\cosh d(O,V')-\cosh d(O,V).
\]
The proof of \cite[Thm.~6.2]{cayley} gives $N_H\ge 2n-1$ at the
$n$th step of a reduced path from $O$. Reversing the edge negates
$N$. Thus the positive normals at $O$ correspond exactly to the
edges directed away from $O$. Each is the last edge of a unique
nonempty reduced word. In particular the root sees every unoriented
odd wall in exactly one of these directions.

\runin{Heights on the two sides}
Write $H_-,H_+$ for the time coordinates of the source and target.
Transport the null frame from the reference edge to this edge.
Now $u,v$ are the time coordinates of the two null vectors, since
the observer is $O$. The midpoint $C$ satisfies
$\sq C=(V+V')/2$ by the corresponding identity at the reference edge.
Pairing with $O$ gives
\[
               H_-=u+v-m,\qquad H_+=u+v+m.
\]
Consequently, knowing both heights determines the sum and product
of the two divisors. The final height alone can lose information
(Figure~\ref{fig:words}).

\newpage
\section{Two half-turns and their denominator}\label{sec:turns}
Work in the root frame. By Lemma~\ref{lem:orbits} the results apply
in every odd integral frame. The half-turn about $X\in\HH$ is the
linear isometry
\[
 J_X Z=2\ip ZX X-Z.
\]
It fixes $X$ and acts by minus the identity on the tangent plane.
Thus $J_C$ is the integral matrix $J$ of \cite[Eq.~(2.7)]{cayley}.
It reverses the wall. Reflection \emph{in} the wall fixes it pointwise
and has determinant $-1$.

In the notation of \cite[\S9]{cayley}, $F_0=C$, $F_P=F$ and the signed
coordinate there is our $t$. We use this projection to compute the
product of the two half-turns and its lattice index.

\begin{theorem}[Two half-turns and their common lattice]\label{thm:turn}
Let $F$ be the foot of the perpendicular from $P\in U_{\N}$ to $W_{\N}$.
In the parametrization \eqref{eq:wall} and the ordered basis
$(e_+,e_-,\N)$,
\begin{equation}\label{eq:translation}
 F=W(t),\qquad t=\tfrac12\log(v/u),\qquad
 [J_FJ_C]=\diag(v/u,u/v,1).
\end{equation}
If $P\in\Lambda$, write $d=\gcd(u,v)$ and
$D=\den(J_F)$, the least positive integer clearing the entries of
$J_F$ on $\LL$. Then
\begin{equation}\label{eq:index}
 D=\frac{uv}{d^2}=[\LL:\LL\cap J_F\LL].
\end{equation}
In particular, $J_F$ is integral if and only if $F=C$.
\end{theorem}
\begin{proof}
We have $\ip P{W(s)}=(u e^s+v e^{-s})/\sq$. Minimization gives
$t$ in \eqref{eq:translation} and
\begin{equation}\label{eq:foot}
 F=\frac{P+m\N}{\sqrt{1+m^2}}
   =\frac{v e_++u e_-}{\sqrt{2uv}},\qquad
 \sinh d(P,W_{\N})=m.
\end{equation}
Now $J_C$ exchanges $e_+,e_-$, while $J_F e_+=(u/v)e_-$ and
$J_F e_-=(v/u)e_+$. Both negate $\N$. This gives the stated order of
the diagonal entries.

Put $a=u/d$ and $b=v/d$. Unimodular changes of basis preserve the
least denominator. The two reduced fractions $b/a,a/b$ have coprime
denominators, giving $D=ab$ since $J_C\LL=\LL$. In these same
coordinates $\LL\cap J_F\LL=b\Z\oplus a\Z\oplus\Z$. Finally $ab=1$
forces $u=v$.
\end{proof}

The translation length $2|t|$ for $t\ne0$ is the familiar length for the product of
two half-turns \cite[Corollary~6.0.6]{cosac}. Formula \eqref{eq:index}
evaluates an intersection index explicitly in this Lorentz lattice.
For comparison, Zou \cite{zou} studies coincidence indices of Euclidean
cubic lattices by normal forms.

\runin{The equality locus}
In the root frame $u=v$ means $X+Y=0$. This is the characteristic
axis of \cite[Prop.~4.3 and Thm.~5.2]{cayley}. On it $m^2-2u^2=-1$. For a given
reading, the existence of a solution only singles out the middle pair.
The two unequal pairs at $m=7$ both have denominator $25$.

\runin{The first collision}
At $(m,u,v)=(3,1,5)$ the integral vector representing $F$ is
$(6,5,-1)$, of square $10$. This represents $F$ in Figure~\ref{fig:white}. In the null basis the two products
$J_FJ_C$ and $J_CJ_F$ have respective diagonals $(5,1/5,1)$ and
$(1/5,5,1)$. Reversing the order preserves the denominator but
reverses the translation.

\newpage
\section{Which denominators occur?}\label{sec:arithmetic}
The integer $D$ measures integrality, while $t$ keeps the order of
the factors. For example, changing $(u,v)$ to $(v,u)$ leaves $D$
unchanged and sends $t$ to $-t$. There is further loss even if one
identifies these two orders.

\begin{prop}[Multiplicity at one reading]\label{prop:fixed}
At a fixed positive odd reading $m$, the possible denominators are
\[
 \left\{\bign/d^2:d\in\Z_{>0},\ d^2\mid\bign\right\},
 \qquad \bign=(m^2+1)/2 .
\]
For each such $D$ there are $2^{\omega(D)}$ ordered pairs, where
$\omega(D)$ counts distinct prime factors. Their signed displacements are
precisely
\begin{equation}\label{eq:unitary}
 \left\{\tfrac12\log(b/a):ab=D,\ a,b>0\text{ integers},\
                                            \gcd(a,b)=1\right\}.
\end{equation}
\end{prop}
\begin{proof}
For each prime $p\mid D$, the full power $p^{v_p(D)}$ must go to
one of $a,b$. The pair $(da,db)$ has greatest common divisor $d$ and product
$\bign$. Theorem~\ref{thm:turn} gives the converse.
\end{proof}

\begin{theorem}[Across readings]\label{thm:pell}
A positive integer $D$ occurs if and only if
\begin{equation}\label{eq:pell}
                 m^2-2D d^2=-1
\end{equation}
has a solution in positive integers. If it occurs, each displacement
in \eqref{eq:unitary} occurs at infinitely many positive readings.
\end{theorem}
\begin{proof}
Necessity follows from $2uv=1+m^2$ and \eqref{eq:index}.
Conversely $m$ is odd and $\bign$ is odd, so $D,d$ are odd. Every
coprime factorization $D=ab$ now gives an observer by
\eqref{eq:recovery} with $(u,v)=(da,db)$. The odd powers of
$m+d\sqrt{2D}$ have norm $-1$ and strictly increasing positive
coefficients. The same $a,b$ work for all those powers.
\end{proof}

No squarefree reduction of $D$ is implicit in \eqref{eq:pell}. The
coefficient of $\sqrt{2D}$ is required to be integral. For background on
negative norm units see Stevenhagen \cite{stevenhagen}.

\runin{An excluded denominator}
Every prime dividing $D$ is $1\bmod4$. This condition allows $17$,
but the negative Pell equation for $34$ has no solution. Indeed,
multiply a putative positive unit of norm $-1$ by a suitable power of
$35+6\sqrt{34}$ to obtain $1\le z=x+y\sqrt{34}<35+6\sqrt{34}$.
Then $y=(z+z^{-1})/(2\sqrt{34})<35/\sqrt{34}<7$.
For $1\le y\le6$ the six candidates for $x^2$ are
$33,135,305,543,849,1223$, none a square.

\runin{One denominator, different displacements}
At $m=57$ we have $\bign=1625=5^2\cdot65$.
The pairs $(5,325)$ and $(25,65)$ both give $D=65$. Their absolute
displacements are $\frac12\log65$ and $\frac12\log(13/5)$.
Section~\ref{sec:inverse} shows how an analytic measurement separates them.

\newpage
\section{From half-turns to slit disks}\label{sec:analysis}
For the moment the wall $W$, the point $X\in W$ and the observer $P$
on a chosen side $U$ are arbitrary real hyperbolic data. Identify the
plane with $\D$ and write
\[
 \lambda_{\D}(z)=\frac{2}{1-|z|^2},\qquad
 \|Df(z)\|_{\D}=\frac{(1-|z|^2)|f'(z)|}{1-|f(z)|^2}.
\]
The norm uses the ambient disk at both ends. We use conformal invariance
and the chain rule in this normalization \cite[Sections~5 and 7]{minda}.

Choose a disk automorphism $\phi_X$ taking $X$ to $0$ and $U$ onto
the right half-disk $V$. Set $B_X(z)=\phi_X(z)^2$. In this coordinate
the half-turn becomes $\zeta\mapsto-\zeta$. Thus $B_X$ is a degree-two
Blaschke product with $B_XJ_X=B_X$, and $B_X|_U$ maps $U$ bijectively
onto $\D\setminus(-1,0]$. Postcomposition with a disk automorphism
does not change its hyperbolic derivative norm.

Let $\Phi:\D\to U$ be a conformal bijection with $\Phi(0)=P$. Mark
$w=B_X(P)$ in the slit disk and send $w$ to zero by a disk
automorphism $L_w$. Its phase may be chosen so that
$S_X=L_w\circ B_X\circ\Phi$ has positive derivative at $0$.
The normalized tip modulus and conformal radius are
\begin{equation}\label{eq:rhor}
 r_X=|L_w(0)|=|w|,\qquad
 \rho_X=|S_X'(0)|=
 \frac{\crad(\D\setminus(-1,0],w)}{1-|w|^2}.
\end{equation}

\begin{lemma}[Two local factors]\label{lem:metric}
Write $\lambda=d(P,W)$ and $\mu_X=d(P,X)$. Then
\begin{align}
 \|D\Phi(0)\|_{\D}&=\tanh\lambda,&
 \|DB_X(P)\|_{\D}&=\tanh\mu_X,\label{eq:two}\\
 r_X&=\tanh^2(\mu_X/2),&
 \rho_X&=\tanh\lambda\,\tanh\mu_X.\label{eq:crad}
\end{align}
\end{lemma}
\begin{proof}
Put $\zeta=\phi_X(P)$. The derivative norm of the square map is
$2|\zeta|/(1+|\zeta|^2)=\tanh\mu_X$, and $r_X=|\zeta|^2$.

To compute the other factor use $V\to\{\Rea z>0\}$ given by
$h(z)=(1-z^2)/(2z)$. Indeed, $2\Rea h(z)=(1-|z|^2)\Rea z/|z|^2$.
For $\Rea y>0$, the two roots of $z^2+2yz-1=0$ have product $-1$.
Neither lies on the circle, so exactly one is inside and it belongs to
$V$. Pulling back the density $1/\Rea y$ gives
\[
 \|D\Phi(0)\|_{\D}=\frac{\lambda_{\D}(\zeta)}{\lambda_V(\zeta)}
 =\frac{2\Rea\zeta}{|1+\zeta^2|}
 =\tanh\lambda .
\]
For the last equality, $\sinh\lambda=2\Rea\zeta/(1-|\zeta|^2)$ by
perpendicular projection in the hyperboloid model. Multiplication
of the two norms gives \eqref{eq:crad}.
\end{proof}

\runin{The choice of center}
The point $X$ is a critical point of $B_X$. Its image is the tip.
The wall is the preimage of the slit. A change of $X$ along the wall
leaves the domain $U$ fixed and changes the map on it. In particular
the first factor of \eqref{eq:two} stays fixed. This observation is the
reason for retaining the intermediate half-disk in the construction.

\newpage
\subsection{Two extremal questions}
Keep the wall and observer fixed and let $X$ vary on $W$. The foot
uniquely minimizes $d(P,X)$, hence also $\rho_X$. For the arithmetic
center and the foot write
\[
 \alpha=\tanh d(P,W),\qquad \beta=\tanh d(P,C),\qquad
 \rho_F=\alpha^2,\quad \rho_C=\alpha\beta.
\]
In the root frame, \eqref{eq:foot} and $\ip PC=(u+v)/\sq$ give
\begin{equation}\label{eq:means}
 \alpha^2=1-\frac{1}{2uv},\qquad
 \beta^2=1-\frac{2}{(u+v)^2}.
\end{equation}
The operation $s\mapsto 1/\sqrt{2(1-s^2)}$ therefore sends $\alpha$
and $\beta$ to the geometric and arithmetic means of $u,v$.

\begin{prop}[Radius difference]\label{prop:radius}
For the same wall and observer,
\begin{equation}\label{eq:loss}
 \frac{\rho_C^2-\rho_F^2}{\rho_F(1-\rho_F)}
 =\tanh^2 t=\left(\frac{v-u}{v+u}\right)^2.
\end{equation}
The arithmetic slit is radial about the marked point if and only if
$F=C$. For an integral observer this is equivalent to $\den(J_F)=1$.
\end{prop}

\begin{proof}
The left side is $(\beta^2-\alpha^2)/(1-\alpha^2)$, which gives
\eqref{eq:loss} by \eqref{eq:means}. In the $\zeta$ coordinate of
Lemma~\ref{lem:metric} with $X=C$, the geodesic carrying the slit passes
through $w=\zeta^2$ precisely when $w\in(0,1)$. This says that $\zeta$
is positive real, the perpendicular through $C$. Apply
Theorem~\ref{thm:turn}.
\end{proof}

\begin{center}
% Figure 3. Exact Mobius images, with the two tip directions aligned.
\begin{tikzpicture}
\pgfmathsetmacro{\ar}{(6-sqrt(2))/(6+sqrt(2))}
\pgfmathsetmacro{\xx}{2/(6+sqrt(2))^2}
\pgfmathsetmacro{\yy}{24*sqrt(2)/(6+sqrt(2))^2}
\pgfmathsetmacro{\fr}{(sqrt(10)-1)/(sqrt(10)+1)}
\foreach \dis/\sg/\lab in {0/1/{C,\ (1,5)},5/0/{F},10/-1/{C,\ (5,1)}}{
\begin{scope}[shift={(\dis,0)},x=1.83cm,y=1.83cm]
\draw[color=slate,semithick,fill=pale] (0,0) circle[radius=1];
\draw[slate,thin,densely dashed] (0,0)--(1,0);
\ifnum\sg=0
  \draw[ochre,very thick] (\fr,0)--(1,0);
  \figmark{ochre}{\fr}{0}
\else
  \draw[sea,very thick] plot[samples=46,domain=0:1,variable=\s]
   ({(\ar+(\ar+1/\ar)*\xx*\s+\ar*\s*\s)/(1+2*\xx*\s+\ar*\ar*\s*\s)},
    {\sg*\s*\yy*(1/\ar-\ar)/(1+2*\xx*\s+\ar*\ar*\s*\s)});
  \figmark{sea}{\ar}{0}
\fi
\figmark{ink}{0}{0}
\node[below,font=\small] at (0,-1.02) {$\lab$};
\end{scope}}
\end{tikzpicture}

\captionof{figure}{The two observers at level $3$ from Figure~\ref{fig:feet}. We rotate
each disk to put the tip on the positive real axis. The arithmetic slits are mirror
images with $\rho_C^2=17/20$. Both foot-centered constructions give the
middle slit with $\rho_F=9/10$.}
\label{fig:slits}
\end{center}

\runin{Fixing the tip instead}
When the tip modulus $r$ is fixed, $\mu_X$ is fixed. Since
$\lambda\le\mu_X$, \eqref{eq:crad} gives
$\rho_X\le4r/(1+r)^2$, with equality exactly for the radial slit.
The radial slit now \emph{maximizes} the radius. The bound itself is
classical. For any univalent self-map fixing $0$ and omitting $r>0$,
compose with $z/(1+z)^2$ and apply the Koebe quarter theorem
\cite[Theorem~8.5]{minda} to the omitted value $r/(1+r)^2$.

\newpage
\section{Recovering the arithmetic from the slit}\label{sec:inverse}
\begin{lemma}[Real parameters]\label{lem:range}
Up to an ambient isometry, allowing reflection, pointed geodesic slit
disks are classified by
\[
               0<r<1,\qquad 0<\rho\le 4r/(1+r)^2.
\]
\end{lemma}
\begin{proof}
Send the tip to $0$ and the ideal end to $-1$. The marked point
becomes $w\in\D\setminus(-1,0]$ with $|w|=r$, by invariance of the
pseudohyperbolic distance between tip and mark. Here $\rho$ is the
relative radius in \eqref{eq:rhor}. Take $\zeta=\sqrt w$ with positive
real part. The proof of Lemma~\ref{lem:metric} yields
\begin{equation}\label{eq:recoverz}
 b=\frac{2\sqrt r}{1+r},\quad
 \frac{\rho}{b}=\frac{M}{\sqrt{1+M^2}},\quad
 M=\frac{2\Rea\zeta}{1-r}.
\end{equation}
For fixed $r$ the real part ranges over $(0,\sqrt r\,]$. Consequently
$\rho$ increases from the open lower endpoint $0$ to $b^2$. Its value
determines $\Rea\zeta$ uniquely. As $|\zeta|=\sqrt r$, only conjugation
remains. Every choice produces a valid mark.
\end{proof}

\begin{proof}[Proof of the recognition theorem]
By the lemma $0<\eta\le b^2<1$ and $E=(b^2-\eta)/(1-\eta)\in[0,1)$.
In an arithmetic realization $b=\beta$, $\eta=\alpha^2=\rho_F$ and
$M=m$. Hence by \eqref{eq:loss},
\[
 \sqrt E=\frac{|u-v|}{u+v},\qquad
 \frac{1+\sqrt E}{1-\sqrt E}=\frac{\max(u,v)}{\min(u,v)}.
\]
Reducing the latter fraction gives $p/q$, so $pq=D$ and
$\bign/(pq)=\gcd(u,v)^2$. This proves necessity.

Conversely suppose the three tests hold. Take $m=M$, $u=dq$, $v=dp$.
Equation \eqref{eq:recovery} constructs a point of $\Lambda$ with
positive reading $m$. The wall factor squared is $\eta$, and
\eqref{eq:loss} gives the specified $E$. Therefore the point factor
squared is $\eta+(1-\eta)E=b^2$. This recovers both $\rho=b\sqrt \eta$ and
$r$, since $r\mapsto 2\sqrt r/(1+r)$ is strictly increasing on $(0,1)$.
The lemma identifies the pointed slit. In the root frame the two
orders are exchanged by $\sigma$ and the stabilizer of $\N$ in $\g$
is trivial. This proves the uniqueness assertions.
\end{proof}

\runin{An equivalent integer test}
Equivalently, compute
\[
 L=\sq\,\frac{1+r}{1-r},\qquad M=\frac{\rho}{\sqrt{b^2-\rho^2}},
 \qquad \ell=\sqrt{L^2-2(1+M^2)}.
\]
Arithmeticity amounts to $M$ being an odd integer and $L,\ell$ being
integers. Indeed \eqref{eq:means} gives $L=u+v$ and $\ell=|u-v|$.
Conversely $L$ and $\ell$ have the same parity, so $(L\pm\ell)/2$
are positive integers of product $(1+M^2)/2$. They recover the given
$r,\rho$ by \eqref{eq:means} and \eqref{eq:crad}.

\runin{Why the last test matters}
Take $M=3$ and $b^2=\rho=9/10$. The slit is radial and the ratio
is $1$, but $(3^2+1)/2=5$ is not a square. This slit arises from the
\emph{foot} at reading $3$. It cannot arise from an arithmetic center.
In contrast, the arithmetic slits in Figure~\ref{fig:slits} have
\[
 r=\frac{6-\sq}{6+\sq},\qquad \rho^2=\frac{17}{20},\qquad
 b^2=\frac{17}{18},\qquad \eta=\frac{9}{10}.
\]
Thus $E=4/9$ and $p/q=5$. The last test gives $d=1$, and we
recover $\{1,5\}$. The equality of the two measured pairs is precisely
the loss of the sign of $t$ under reflection.

\newpage
\subsection{What survives after normalization}
The pair $(m,H)$ already determines the observer up to reflection
by \cite[Cor.~4.1]{cayley}. The inverse step recovers both integers from
the analytic data, since $m=M$ and $H=L-M$.
It also characterizes which pointed slits can supply them.

At any reading $m$ the two radii determine $E$ in \eqref{eq:loss}.
The arithmetic slit alone determines both radii, by
\eqref{eq:recognition}. The quantity $E$ is the part independent
of the common divisor of $u,v$.

\begin{cor}[Radius values at fixed denominator]\label{cor:values}
Suppose $D$ occurs. At each reading where it occurs, the distinct
normalized differences for this $D$ are exactly
\[
 \left\{\left(\frac{p-q}{p+q}\right)^2:
       pq=D,\ \gcd(p,q)=1,\ p\ge q>0,\ p,q\in\Z\right\}.
\]
For $D>1$ the set has $2^{\omega(D)-1}$ elements and largest element
$((D-1)/(D+1))^2$. Each occurs at infinitely many readings. For $D=1$
the only value is zero.
\end{cor}
\begin{proof}
Theorem~\ref{thm:pell} and Proposition~\ref{prop:fixed} give the list.
The ratio $p/q$ is recovered from $E$, so different unordered coprime
pairs cannot coincide. The largest ratio is $D/1$.
\end{proof}

For fixed $m$ the factor $\eta=m^2/(1+m^2)$ is constant. Thus $E$ and
$\rho_C$ order the pairs in exactly the same way. The denominator alone
does not give this ordering.

\begin{center}
\small
\renewcommand{\arraystretch}{1.19}
\begin{tabular}{@{}r r r r r r@{}}
\toprule
$m$ & $\{u,v\}$ & $d$ & $D$ & $\sqrt E$ & $\rho_C^2$\\
\midrule
$3$ & $1,5$   & $1$ & $5$ & $2/3$ & $17/20$\\
$7$ & $5,5$   & $5$ & $1$ & $0$ & $2401/2500$\\
$7$ & $1,25$  & $1$ & $25$ & $12/13$ & $16513/16900$\\
\midrule
$57$ & $25,65$ & $5$ & $65$ & $4/9$ & $\eta^2+\eta(1-\eta)(4/9)^2$\\
$57$ & $13,125$ & $1$ & $1625$ & $56/69$ & $\eta^2+\eta(1-\eta)(56/69)^2$\\
$57$ & $5,325$ & $5$ & $65$ & $32/33$ & $\eta^2+\eta(1-\eta)(32/33)^2$\\
\bottomrule
\end{tabular}
\captionof{table}{Selected pairs, with $\eta=3249/3250$ in the last three
rows. The middle of these three radii has the largest denominator.}
\label{tab:example}
\end{center}

\runin{What the mark adds}
Send $C$ to zero and the observer's side to the right half-disk.
In the orientation of our null basis the coordinate is
\[
       \zeta=\frac{\sq\,m+i(u-v)}{u+v+\sq},
         \qquad w=\zeta^2.
\]
Indeed the hyperboloid components in the frame
$(C,-\N,-W'(0))$ are $((u+v)/\sq,m,(u-v)/\sq)$.
The sign of $\Im w$ recovers the order when $u\ne v$. Forgetting that
sign gives precisely the ambiguity in the recognition theorem. The
two observations at reading $3$ have the same numerical data $(r,\rho)$,
even though their marked disks differ by reflection.

\newpage
\subsection{Which word produced the slit?}\label{sec:prefix}
Keep the observer at $O$. For a nonempty reduced word $w$, take the
wall crossed on its last step. Square about the arithmetic center of
this wall. Denote the two measurements by
$\mathcal S(w)=(r_C,\rho_C)$. A symmetry of the square permutes
$A,B,A^{-1},B^{-1}$ in their cyclic order or its reverse. It acts
by the \emph{same} permutation at every position.

\begin{theorem}[Recovering a word]\label{thm:prefix}
The map $\mathcal S$ gives a bijection from nonempty reduced words
modulo the eight square symmetries to the measurement pairs of all
arithmetic slits. The data determine the length $n$. Exactly
$(3^{n-1}+1)/2$ distinct pairs occur at length $n\ge1$. The only
radial class at that length is represented by $A^n$.
\end{theorem}
\begin{proof}
A quarter-turn cycles the letters and the reflection $\sigma$ fixes
$A$ and interchanges $B,B^{-1}$. These actions follow by conjugating
the generators of \cite[Eqs.~(2.7) and (3.2)]{cayley}. They fix $O$
and preserve the measurements, allowing reflection. Rotate the last
letter to $A$ and write the word as $xA$. Acting by $x^{-1}$ sends
its last edge to $O\to AO$ and the observer to $P=x^{-1}O$.

Conversely take the unordered pair $\{u,v\}$ and positive reading
$m$ from the recognition theorem. Choose one order. In the reference
frame \eqref{eq:recovery} gives $P$. By \cite[Cor.~3.2]{cayley}
there is exactly one reduced word $g$ with $gO=P$. Applying $g^{-1}$
moves the observer to $O$ and the edge to $g^{-1}O\to g^{-1}AO$.
Since the reading is positive, the edge points away from $O$ by
Section~\ref{sec:duality}. Thus $g^{-1}A$ is reduced, has length
$|g|+1$, and gives the prescribed slit data. For an input $xA$
as above, uniqueness gives $g=x^{-1}$ when the original order is
used. This proves that the two constructions are inverse.

Reversing the order replaces $P$ by $\sigma P$, hence $g$ by
$\sigma g\sigma$. This is exactly the residual reflection fixing the
last letter. Of the $3^{n-1}$ reduced words ending in $A$, only
$A^n$ is fixed, since a fixed word uses only $A,A^{-1}$. This gives
the count. The fixed case is exactly $u=v$, hence exactly the radial
case by Proposition~\ref{prop:radius}.
\end{proof}

\begin{center}
% Figure 4. The dyadic paths use a common scale and first letter A.
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,font=\small]
\begin{scope}[shift={(0.0,0)}]
\fill[pale,rounded corners=2.5pt] (-1.40,-.29) rectangle (1.40,1.25);
\node[text=ink] at (0,1.56) {$ABA^{-1}$};
\draw[sea,very thick] (-1.120,0.000)--(0.160,0.000);
\draw[sea,very thick] (0.160,0.000)--(0.160,0.640);
\draw[ochre,line width=1.6pt] (0.160,0.640)--(-0.160,0.640);
\fill[ink] (-1.120,0.000) circle[radius=1.7pt];
\fill[ink] (0.160,0.000) circle[radius=1.7pt];
\fill[ink] (0.160,0.640) circle[radius=1.7pt];
\fill[ochre] (-0.160,0.640) circle[radius=1.7pt];
\node[text=ink] at (0,-.62) {$m=5$};
\node[text=sea] at (0,-1.13) {$\{1,13\}$};
\end{scope}
\begin{scope}[shift={(3.01,0)}]
\fill[pale,rounded corners=2.5pt] (-1.40,-.29) rectangle (1.40,1.25);
\node[text=ink] at (0,1.56) {$ABA$};
\draw[sea,very thick] (-1.120,0.000)--(0.160,0.000);
\draw[sea,very thick] (0.160,0.000)--(0.160,0.640);
\draw[ochre,line width=1.6pt] (0.160,0.640)--(0.480,0.640);
\fill[ink] (-1.120,0.000) circle[radius=1.7pt];
\fill[ink] (0.160,0.000) circle[radius=1.7pt];
\fill[ink] (0.160,0.640) circle[radius=1.7pt];
\fill[ochre] (0.480,0.640) circle[radius=1.7pt];
\node[text=ink] at (0,-.62) {$m=13$};
\node[text=sea] at (0,-1.13) {$\{5,17\}$};
\end{scope}
\begin{scope}[shift={(6.02,0)}]
\fill[pale,rounded corners=2.5pt] (-1.40,-.29) rectangle (1.40,1.25);
\node[text=ink] at (0,1.56) {$ABB$};
\draw[sea,very thick] (-1.120,0.000)--(0.160,0.000);
\draw[sea,very thick] (0.160,0.000)--(0.160,0.640);
\draw[ochre,line width=1.6pt] (0.160,0.640)--(0.160,0.960);
\fill[ink] (-1.120,0.000) circle[radius=1.7pt];
\fill[ink] (0.160,0.000) circle[radius=1.7pt];
\fill[ink] (0.160,0.640) circle[radius=1.7pt];
\fill[ochre] (0.160,0.960) circle[radius=1.7pt];
\node[text=ink] at (0,-.62) {$m=21$};
\node[text=sea] at (0,-1.13) {$\{13,17\}$};
\end{scope}
\begin{scope}[shift={(9.03,0)}]
\fill[pale,rounded corners=2.5pt] (-1.40,-.29) rectangle (1.40,1.25);
\node[text=ink] at (0,1.56) {$AAB$};
\draw[sea,very thick] (-1.120,0.000)--(0.160,0.000);
\draw[sea,very thick] (0.160,0.000)--(0.800,0.000);
\draw[ochre,line width=1.6pt] (0.800,0.000)--(0.800,0.320);
\fill[ink] (-1.120,0.000) circle[radius=1.7pt];
\fill[ink] (0.160,0.000) circle[radius=1.7pt];
\fill[ink] (0.800,0.000) circle[radius=1.7pt];
\fill[ochre] (0.800,0.320) circle[radius=1.7pt];
\node[text=ink] at (0,-.62) {$m=17$};
\node[text=sea] at (0,-1.13) {$\{5,29\}$};
\end{scope}
\begin{scope}[shift={(12.04,0)}]
\fill[pale,rounded corners=2.5pt] (-1.40,-.29) rectangle (1.40,1.25);
\node[text=ink] at (0,1.56) {$AAA$};
\draw[sea,very thick] (-1.120,0.000)--(0.160,0.000);
\draw[sea,very thick] (0.160,0.000)--(0.800,0.000);
\draw[ochre,line width=1.6pt] (0.800,0.000)--(1.120,0.000);
\fill[ink] (-1.120,0.000) circle[radius=1.7pt];
\fill[ink] (0.160,0.000) circle[radius=1.7pt];
\fill[ink] (0.800,0.000) circle[radius=1.7pt];
\fill[ochre] (1.120,0.000) circle[radius=1.7pt];
\node[text=ink] at (0,-.62) {$m=41$};
\node[text=sea] at (0,-1.13) {$\{29,29\}$};
\end{scope}
\end{tikzpicture}

\captionof{figure}{All five classes at depth three, drawn in dyadic coordinates.
The last step selects the wall. The labels give the reading $m$ and
the unordered pair $\{u,v\}$. The two paths $AAB$ and $ABB$ have
the same final height $u+v+m=51$ but different slits.}
\label{fig:words}
\end{center}

\runin{Decoding the two paths of height 51}
For $m=17$ take $(u,v)=(5,29)$. Equation~\eqref{eq:recovery} gives
$P=(17,12,12)=B^2O$, so the word ending in $A$ is $B^{-2}A$.
A quarter-turn gives $AAB$. For $m=21$ take $(13,17)$. Now
$P=(9,-4,8)=A^{-1}BO$, giving $B^{-1}AA$ and hence $ABB$.
The penultimate heights are $17$ and $9$ respectively.

\runin{Infinite addresses}
If two infinite words have identical data at every depth, the finite
sets of symmetries matching their prefixes are nested and nonempty.
One symmetry matches the full words. For example, interchanging $A,B$
exchanges the two addresses of $(1+i)/2$ on page~2. Their measurements
agree at every depth, yet the prime ends differ.
\newpage
\subsection{Sharp bounds at a fixed depth}\label{sec:bounds}
For a word $w$ of length $n\ge1$ write $\delta_w$ for the Euclidean
chord diameter of the Klein arc of all infinite continuations of $w$.
The normal height is $m$ because the observer is $O$. The arc
description in \cite[Thm.~6.2]{cayley} and \eqref{eq:means} give
\begin{equation}\label{eq:chord}
 \delta_w=\frac{2}{\sqrt{1+m^2}},\qquad
 \rho_F=1-\frac{\delta_w^2}{4},\qquad
 \rho_C^2=\rho_F\left(1-\frac{2}{(u+v)^2}\right).
\end{equation}
Thus the foot records the diameter. The arithmetic center also
detects the sum of the endpoint heights.

\begin{theorem}[Extremal slits]\label{thm:bounds}
Put $h_n=2n-1$, $s_n=2+2n(n-1)$ and
$R_n=(n-\tfrac12)\arcosh 3$. At depth $n$,
\begin{align}
 \frac{s_n-\sq}{s_n+\sq}&\le r_C\le\tanh^2(R_n/2),\label{eq:tipbounds}\\
 \frac{h_n^2}{1+h_n^2}\left(1-\frac{2}{s_n^2}\right)
   &\le\rho_C^2\le\tanh^4 R_n.\label{eq:radbounds}
\end{align}
Both lower bounds are attained by the length-$n$ prefix of
$(ABA^{-1}B^{-1})^\infty$. Both upper bounds are attained by $A^n$.
For either measurement the extremizers at each end are unique
up to square symmetry.
\end{theorem}
\begin{proof}
The primitive future null lifts of the two endpoints of the last
wall are the translates of $e_+,e_-$. Their time coordinates are their pairings
with $O$, namely $u,v$ in the wall frame. The proofs of
\cite[Thm.~6.2 and Prop.~6.4]{cayley} give $m\ge h_n$ and $u+v\ge s_n$.
To track equality, let $l,r$ be the endpoint heights at step $j$
and $h$ the corresponding normal height. By the subdivision in that proof
the new inner endpoints have heights $2l+r+2h$ and $l+2r+2h$.
The three possible increments in the sum are therefore
\[
             2l+2h,\quad 2l+2r+4h,\quad 2r+2h.
\]
Each is at least $4j$. Starting at two gives $s_n$. For $n>1$,
equality at the last step requires an outer child retaining a
height-one endpoint. Hence $u+v=s_n$ forces
$\{u,v\}=\{1,s_n-1\}$ and $m=h_n$ by $2uv=1+m^2$.
The same holds at $n=1$.

The commutator ray has these heights by \cite[Prop.~6.4]{cayley}.
Now $r_C=(u+v-\sq)/(u+v+\sq)$ by the integer test on page~10.
Together with \eqref{eq:chord} this proves both lower bounds. Attaining either
forces the minimum sum by strict monotonicity.
Theorem~\ref{thm:prefix} now gives uniqueness.

The path through successive centers to the midpoint of the last
edge has length $R_n$, since each edge has length $\arcosh 3$.
Hence $d(O,W)\le d(O,C)\le R_n$. Lemma~\ref{lem:metric} gives both
upper bounds. For $A^n$ the centers lie on one geodesic perpendicular
to the wall, giving equality. Attaining either upper bound requires
$d(O,C)=R_n$. The path then realizes the distance, so its last
segment is part of the geodesic from $O$ perpendicular to the wall.
Thus $F=C$ and Theorem~\ref{thm:prefix} applies again.
\end{proof}

\newpage
\section{A transverse distance and its missing values}\label{sec:gap}
Let $\diam$ be the geodesic $X+Y=0$ in the root frame. By \eqref{eq:means},
\begin{equation}\label{eq:gap}
 \Delta=\frac1{1-\beta^2}-\frac1{1-\alpha^2}
 =\frac{(u-v)^2}{2}=\sinh^2 d(P,\diam).
\end{equation}
Use the unit normal $(0,1,1)/\sq$. For integral observers
$u,v\equiv1\bmod4$, so $k=(v-u)/4=(X+Y)/4$ is integral and $\Delta=8k^2$.
Since $\ip P{\sigma P}=1+2\Delta$, $k=1$ gives the sharp separation
$17$ of \cite[Prop.~4.2]{cayley}. For the axis generator $A$,
\cite[Prop.~4.3]{cayley} gives the displacement directly from the slit,
\[
  \cosh d(P,A^{-1}P)-3=2\Delta
     =\frac{2E}{(1-\alpha^2)(1-E)} .
\]

\begin{theorem}[Transverse values]\label{thm:transverse}
For a signed integer $k$ put $n=1+8k^2$. The value $k$ occurs for an
integral observer of positive reading if and only if every prime
$p\equiv3\bmod8$ occurs in $n$ to even exponent.
On the full upper sheet, allowing both signs of the reading, the number
of orbits at this $k$ under translation by the generator of the
characteristic axis is then
\begin{equation}\label{eq:normcount}
                \prod_{\substack{p\mid n\\p\equiv1\ (8)}}(v_p(n)+1).
\end{equation}
Every such orbit contains infinitely many points of positive reading.
\end{theorem}
\begin{proof}
Write $X=2k+j,\ Y=2k-j$. The full sheet condition becomes
\[
              H^2-2j^2=n,\qquad H>0,\qquad m=H-2j.
\]
Here $j\in\Z$ since $X,Y$ are even. Conversely the norm equation
forces $H$ odd and $j$ even, by reduction modulo eight. Multiplying $H+j\sq$ by
$\epsilon=3+2\sq$ fixes $k$ and acts by
$(H,j)\mapsto(3H+4j,2H+3j)$. This is the generator $A$ of
\cite[Cor.~3.2]{cayley}. In each orbit the powers
$\epsilon^{-s}$ for large positive $s$ give $j<0$, hence $m>0$.

We spell out the elementary norm count. The ring $\Z[\sq]$ is
norm-Euclidean, since rounding the two coefficients of a quotient
gives an approximation with error of absolute norm at most
$1/2$. The totally positive units are generated by $\epsilon$.
Indeed, reducing such a unit to $[1,\epsilon)$ puts its integral
rational part in $[1,3)$, and only $1$ is possible.
For the splitting criterion see also \cite[Section~5]{conrad}.

For an odd prime $p\mid n$ we have $(4k)^2\equiv-2\pmod p$.
The supplementary laws of quadratic reciprocity give $p\equiv1,3\bmod8$.
In $\Z[\sq]$, these primes respectively split and remain inert, by the
factorization of $x^2-2$ modulo $p$. An inert prime forces even
exponent. A split prime gives $v_p(n)+1$ ways of distributing its
exponent between the two conjugate primes. Each distribution gives
an element of norm $n$ up to a unit, since $1+\sq$ has norm $-1$.
Choose the sign to make both embeddings positive. The remaining
freedom is exactly multiplication by powers of $\epsilon$.
\end{proof}

\runin{Small values}
At $k=1$ we have $n=9$, giving one orbit. At $k=2$ we have
$n=33=3\cdot11$, with both inert exponents odd. At $k=6$ the
integer $n=289=17^2$ gives three orbits. The orbit count uses a
fixed sign of $k$ even though the two radii only determine $|k|$.

\newpage
\section{Application to successive corrections}\label{sec:sequence}
The wall and the center may change at each step.
At a single step, put the observer of an odd integral frame at $0$ by
an orientation-preserving hyperbolic isometry. For $X=C$ or $F$ there
are two available maps. The first is the quadratic quotient $B_X$,
postcomposed with a disk automorphism so that it fixes
zero and has positive derivative there. The second is the normalized
univalent slit map $S_X$ of Section~\ref{sec:analysis}. Use $e=1$ for
the quotient and $e=2$ for the slit. Set $\chi=1$ for $X=C$ and
$\chi=0$ for $X=F$.

\begin{prop}[Derivative of a sequence]\label{prop:seq}
Let $D_0\subseteq\D$ be a simply connected domain containing zero.
At step $j$ choose one of the above maps $U_j$ in its own frame,
with reading $m_j>0$ and normalized difference $E_j$.
For a quotient require its critical value to lie outside $D_j$.
For a slit require $D_j\subseteq U_j(\D)$. Define
\[
 D_{j+1}=\Comp_0 U_j^{-1}(D_j),\qquad
 G_n=U_0\circ\cdots\circ U_{n-1}.
\]
Here $\Comp_0$ denotes the connected component containing zero.
For every finite prefix,
\begin{equation}\label{eq:seq}
 \frac{\crad(D_0,0)}{\crad(D_n,0)}
   =G_n'(0)
   =\prod_{j<n}
   \left(\frac{m_j}{\sqrt{1+m_j^2}}\right)^{e_j}
   \left(1+\frac{\chi_j E_j}{m_j^2}\right)^{1/2}.
\end{equation}
If every closed disk centered at zero of radius less than one is
eventually contained in all $D_n$, this product tends to
$\crad(D_0,0)$.
\end{prop}
\begin{proof}
The two admissibility conditions give a biholomorphic inverse branch
fixing zero. In the quadratic case the unbranched covering over the
simply connected domain is trivial. Thus $G_n|_{D_n}$ is biholomorphic
onto $D_0$. The first equality follows by conformal covariance.
For either operation the derivative obtained with $C$ divided by that
obtained with $F$ is
$\beta/\alpha=(1+E/m^2)^{1/2}$ by \eqref{eq:loss}.
The foot gives $\alpha^e$. This proves the second equality by the
chain rule. Under the stated exhaustion, monotonicity squeezes
$\crad(D_n,0)$ to one.
\end{proof}

\runin{Scope}
Changing centers can invalidate a step or alter later domains.
For convergence hypotheses see Henrici \cite{henrici} and the
omitted-point rule of Deng, Jiang and Zhang \cite[Theorem~2.1]{deng}.
The next example shows why escape of the omitted values alone
does not establish exhaustion.

\runin{A legal sequence that does not exhaust}
Take $D_0=\{|z|<1/4\}$ and $m_j+d_j\sq=(1+\sq)^{2j+3}$.
Use the walls $N_j=(m_j,d_j,-d_j)$ at $O$ and the quadratic maps
centered at their feet. Here $\sq F_j=(2d_j,m_j,-m_j)$ is integral,
so $C_j=F_j$. The critical values have modulus
$(\sqrt{1+m_j^2}-1)/(\sqrt{1+m_j^2}+1)>1/2$. For $|z|\le1/2$,
Schwarz--Pick applied to $U_j(z)/z$ at $0$ gives
$|U_j(z)-z|\le\tfrac32(1-U_j'(0))$. Since $m_0=7$ and
$m_{j+1}>5m_j$, summing from the innermost factor gives
\[
 |G_n(z)-z|\le\tfrac34\sum_{j\ge0}m_j^{-2}
 \le\frac{3}{4\cdot49}\frac{25}{24}<\tfrac14 .
\]
Thus $G_n$ sends $|z|=1/2$ outside $D_0$. Since $G_n(D_n)\subseteq
D_0$ and $D_n$ is connected and contains zero, $D_n$ stays inside
that circle. The critical value at the next step is outside it.
This proves admissibility by induction and rules out exhaustion.

\newpage
\section*{Notes on related work and verification}
\addcontentsline{toc}{section}{Notes on related work and verification}
Panti's odd unimodular intervals give the integral frames used here
\cite{panti}. Reflection in a wall fixes the wall pointwise, whereas
our half-turn reverses it. Oh and Shah \cite{ohshah} study asymptotic
orbit distributions on one-sheeted hyperboloids. We count exact
readings and denominators.

Kraus and Roth \cite{kraus} study extremal problems for prescribed
critical sets. Here the critical point moves along a fixed wall.
The inverse problem is to recognize its arithmetic position from
two measurements of the resulting slit.

The dyadic domain and the count of approaches are taken from
\cite{ideal}. The integral tree, divisor coordinates, signed foot
and Klein arc estimates come from \cite{cayley}. We use them to
pass between a pointed slit, the half-turn lattice index and the
word of the last wall. Section~\ref{sec:sequence} gives a separate
application of the derivative formulas.

% Two Centers of a Hyperbolic Wall
% Divisor pairs, integral half-turns and conformal slit maps
% Contributor: Mingli Yuan, ORCID 0000-0002-6202-5671
% English source, candidate for version 3, 23 December 2026
% Primary subject: math.MG. Secondary subject: math.CV. Related: math.NT.
% MSC2020 primary: 51M10. Secondary: 30C20, 11D09.
% License: CC BY 4.0. Text origin: primarily AI-generated. Tool: OpenAI Codex.
% Geometric input: https://hexagonmath.org/2612.06341v1
% Arithmetic input: https://hexagonmath.org/2612.01745v2
% All drawings are supplied as editable TikZ files.
% Abstract
% An odd integral wall in the hyperbolic plane has a center selected by
% the lattice. An observer singles out a second point by perpendicular
% projection. Squaring about the first center produces a pointed
% geodesic slit disk. We characterize these disks by the tip modulus
% and the conformal radius. The two numbers recover the unordered
% divisor pair and the exact denominator of the half-turn about the foot.
% With the observer at the root they also recover the entire reduced
% word leading to the wall, up to a symmetry of the square.
% At each depth the smallest tip modulus and conformal radius occur
% along a commutator ray and the largest along a straight branch.
\runin{Contributions and verification}
Mingli Yuan developed the original Cayley construction and proposed
studying the two centers by conformal mapping. OpenAI Codex helped
derive and check the results, including recovery of the word and the
bounds at fixed depth, prepared the figures and tests, and drafted
most of the English text. The proofs are mathematical arguments
supplemented by finite checks. They have not been formally verified.
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}